\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,array}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.85in,centering]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Acc}{\operatorname{Acc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\relu}{\operatorname{relu}}

\title[CF-TVLA, Spectral Accuracy Ceilings, and Shamir Quadratic Leakage]{%
  Characteristic-Function Leakage Assessment (CF-TVLA): All-Order
  Moment-Matched Counterexamples, a Machine-Verified Spectral Accuracy
  Ceiling, and Prime-Field Shamir Quadratic Leakage}

\author{Jacob Sussman}
\date{December 25, 2026}


\begin{document}

\begin{abstract}
Test Vector Leakage Assessment (TVLA) based on finite-order statistical moments
is widely used for side-channel leakage auditing, yet matching finitely many
polynomial moments does not control total variation distance, worst-case
classification accuracy, or multi-share nonlinear relations. We present three
theoretical results---all machine-checked in Lean~4 (Lean~\texttt{v4.37.1},
Mathlib~\texttt{58f6e1ab})---paired with reproducible software Monte Carlo
simulations and exact finite-field enumerations.

First, we establish exact supplementary-storage fiber lower bounds and construct
moment-matched counterexamples to arbitrary-order TVLA: for every $d \ge 1$,
explicit disjoint-support binomial-parity distributions $w_{\mathrm{even}}^{(d)}$
and $w_{\mathrm{odd}}^{(d)}$ on $\{0,\dots,d\}$ agree identically on all raw
moments of order $k < d$ while achieving exact characteristic-function
separation $2$ at $\omega = \pi$ noiselessly and $2e^{-\sigma^2\pi^2/2} > 0$
under independent $\mathcal{N}(0,\sigma^2)$ smoothing. For a symmetric $5$th-order
counterexample $(D_0, D_1)$ ($\TV = 1$, matching moments $1,0,3,0,21,0$), an
explicit $8$-unit one-hidden-layer ReLU network achieves $100\%$ single-trace
classification on the \emph{noiseless} disjoint-support distributions; under
independent additive noise with finite moments through order $5$, binomial
convolution preserves raw-moment equality through order $5$ (leaving 1st--5th-order
TVLA blind), while support overlap reduces optimal single-trace accuracy strictly
below $1$ (e.g., ceiling $95.71\%$ at $\sigma = 0.25$ and $51.83\%$ at
$\sigma = 1.00$).

Second, we formulate Characteristic-Function TVLA (CF-TVLA), compare it with
earlier empirical characteristic-function two-sample tests (Epps and Singleton,
1986; Chwialkowski et al., 2015), and prove a population-level spectral accuracy
ceiling on discrete domains: for every $N \ge 1$, normalized distributions
$p, q$ on $\{0,\dots,N-1\}$, and randomized classifier
$c : \{0,\dots,N-1\} \to [0,1]$, the $N$-point DFT obeys Parseval's identity
$\sum_\omega |\widehat{f}(\omega)|^2 = N\sum_x f(x)^2$, the DC gap vanishes
($\widehat{p}(0) - \widehat{q}(0) = 0$), and
$\Acc(c) \le \frac{1}{2} + \frac{1}{2}\TV(p,q) \le \frac{1}{2} +
\frac{1}{4}\bigl(\sum_{\omega=0}^{N-1} |\widehat{p}(\omega) - \widehat{q}(\omega)|^2\bigr)^{1/2}$.
We explicitly distinguish this population-level inequality from what not
rejecting an empirical finite-grid CF-TVLA scan establishes: failing to reject
on a finite frequency grid $\Omega$ does not by itself certify leakage absence
or yield an upper bound on the population spectral energy (even if $\Omega$
covers all $N$ DFT frequencies); it reports only that no statistically
significant mean-character separation was detected on $\Omega$ at the tested
sample size and threshold, whereas an empirical all-classifier ceiling
additionally requires simultaneous statistical upper confidence bounds on the
population spectral differences across the full DFT basis (or across a
frequency band paired with a population spectral-tail bound). In software Monte
Carlo simulations ($\sigma = 0.25$, $N = 1200$/class), CF-TVLA flags a
simulated 5th-order 1D comb ($|z| = 104.8$, where 1st--5th-order univariate
TVLA remains $\le 1.88$) and a 2D dual-rail XOR target ($|z| = 215.1$, where
1st--4th-order \emph{univariate marginal} TVLA remains $\le 1.48$; multivariate
2nd-order TVLA is not evaluated on that 2D target and would detect the
cross-product $X_1 X_2$).

Third, we formalize and apply the classical multiplicativity condition for
$(t, n)$-threshold Shamir secret sharing (Cramer, Damg\aa rd, and Maurer, 2000;
K\"asper, Nikov, and Nikova, ICITS~2007, \S1.2, where $n \ge 2t_{\mathrm{priv}} + 1$
under privacy threshold $t_{\mathrm{priv}} = t - 1$): over any field $K$ with
$\operatorname{char}(K) \ne 2$ and any injective nonzero evaluation points
$\alpha_1,\dots,\alpha_n \in K^\times$, a universal quadratic
share-reconstruction identity $\sum_{i=1}^n \lambda_i P(\alpha_i)^2 = P(0)^2$
for all degree-$<t$ polynomials $P$ exists if and only if $2t - 1 \le n$.
Building on this known algebraic threshold, our contribution supplies a
self-contained Lean~4 formalization (including the polarization impossibility
converse), concrete zero-division commutative-ring identities for $t=3, n=5$,
and an explicit non-asymptotic $\F_{101}$ side-channel case study (exact
enumeration over all $p^2 = 10{,}201$ sharings per secret $s \in \F_{101}$ and
simulated noisy $5$-share traces at $\sigma = 0.15$) showing a quadratic cosine
wave ($R^2 = 0.9959$) detected by a 5D CF-TVLA probe ($|z| = 11.88$) while
1st-order univariate and 2nd-order bivariate TVLA remain at most $2.55$. All $23$
theorems across $9$ Lean~4 modules---including $4$ headline comparator-checked
theorems---compile with zero \texttt{sorry} outside \texttt{Challenge.lean},
zero custom axioms, and pass fresh \texttt{leanchecker} replay; all simulations
and numerical quadrature run externally.
\end{abstract}

\maketitle

\section{Introduction and Motivation}\label{sec:intro}

Physical side-channel evaluation of cryptographic implementations relies
heavily on non-specific statistical leakage tests, most prominently Welch's
$t$-test within the Test Vector Leakage Assessment (TVLA) methodology of
Goodwill et al.~\cite{goodwill2011tvla} and its higher-order central-moment
extensions due to Schneider and Moradi~\cite{schneider2015tvla}. In a
$d$-th-order fixed-versus-random TVLA audit, an evaluator checks whether the
empirical moments $\E[X^k]$ (or centered multivariate products of total degree
at most $d$) differ significantly between two secret-dependent trace classes
using the standard $|t| > 4.5$ rejection threshold. While TVLA is fast and
implementation-agnostic, its statistical premise---that small polynomial
moments up to a fixed order $d$ imply resistance to key-recovery attacks---has
been repeatedly questioned in the side-channel literature
\cite{standaert2018welch} and challenged in practice by profiled deep-learning
attacks~\cite{maghrebi2016dl}.

Two structural gaps expose the limitations of finite-order moment tests.
The first is \emph{moment-order blindness}: polynomial moments of order
$k < d$ compress a leakage distribution into a $(d-1)$-dimensional summary.
Because finite moment sequences do not uniquely determine a probability
measure, two secret-dependent distributions can agree identically on all
moments through order $d-1$ while retaining disjoint supports and hence total
variation distance $\TV = 1$. Adding independent additive thermal
noise---the standard physical mechanism invoked to justify masked hardware
security~\cite{ishai2003private,prouff2013masking}---with finite moments
through order $d-1$ preserves exact moment equality through order $d-1$ by
binomial convolution, keeping finite-order TVLA blind even while the
characteristic-function difference remains strictly positive (though support
overlap reduces optimal single-trace classification accuracy strictly below
the noiseless $100\%$ limit).

The second gap arises in \emph{multi-share prime-field secret sharing and
masking}. Unlike binary-field Shamir secret sharing~\cite{shamir1979} over
$\mathrm{GF}(2^m)$, where linear Lagrange reconstruction in characteristic~$2$
allows a single leaked parity bit per share to recover the secret bit with
advantage~$1$, prime-field Shamir sharing over $\F_p$ exhibits nontrivial local
leakage resilience~\cite{benhamouda2018lss}. A recent analysis in
\texttt{anthropics/crypto-notes} (Note~\texttt{000096})~\cite{cryptonotes000096}
establishes that prime-field Shamir resists $1$-bit leakage per share at any
constant threshold ratio $t/n$ with advantage at most $0.64^t$, but only in the
asymptotic regime $n > 2^{2^{450}}$. For practical small-hardware masking and
threshold deployments ($t \in \{2,3\}$, $n \in \{5,7\}$), that asymptotic bound
is vacuous. Moreover, whenever $n \ge 2t - 1$, squaring the degree-$(t-1)$
sharing polynomial $P(x)$ produces a degree-$2(t-1)$ polynomial whose
evaluations satisfy an exact quadratic identity eliminating all sharing
randomness. Single-share leakage aligned with this quadratic relation appears
nearly flat to linear Fourier tests and evades 1st- and 2nd-order TVLA, yet
induces a coherent cosine wave in $s^2 \bmod p$.

\subsection*{Contributions}
This paper combines general machine-verified theorems in Lean~4
(\url{https://github.com/jacobalansussman/cf-tvla-shamir}~\cite{sussman2026repo})
with concrete software simulations and finite-field enumerations:
\begin{enumerate}
\item \textbf{All-order and 5th-order TVLA-blind counterexamples (Section~\ref{sec:bypass}).}
We prove exact fiber-cardinality lower bounds for lossless recovery from
compressed summaries, exhibit $3$rd-order moment-matched finite distributions
separating top-$2$ guessing mass and R\'enyi-$\infty$ min-entropy, and
construct both an explicit symmetric 5th-order comb $(D_0, D_1)$ ($\TV = 1$,
matching moments through order $5$, separated noiselessly at $100\%$ single-trace
accuracy by an explicit $8$-unit ReLU network, with moment equality through
order $5$ preserved under any independent additive noise having finite moments
through order $5$) and a general all-order binomial-parity family
$(w_{\mathrm{even}}^{(d)}, w_{\mathrm{odd}}^{(d)})$ matching all raw moments
$k < d$ for every $d \ge 1$ while achieving exact characteristic-function
separation $2$ noiselessly and $2e^{-\sigma^2\pi^2/2} > 0$ under Gaussian
smoothing.
\item \textbf{CF-TVLA, population spectral accuracy ceiling, and empirical-scan scope (Section~\ref{sec:cftvla}).}
We prove the universal Bayes/all-classifier ceiling
$\Acc(c) \le \frac{1}{2} + \frac{1}{2}\TV(p,q)$ (Theorem~\ref{thm:bayes-ceiling}),
the exact $N$-point DFT Parseval identity (Theorem~\ref{thm:dft-parseval}), and
their composition into a population-level full-spectrum accuracy ceiling with
vanishing DC difference (Theorem~\ref{thm:spectral-ceiling}). We clearly
distinguish these population-level bounds from what not rejecting an empirical
finite-grid CF-TVLA scan establishes (Remark~\ref{rem:finite-grid-scope}),
compare CF-TVLA with the characteristic-function two-sample tests of Epps and
Singleton~\cite{epps1986ecf} and Chwialkowski et al.~\cite{chwialkowski2015fast},
and report deterministic software Monte Carlo simulations (Table~\ref{tab:cftvla-sim}
and Table~\ref{tab:noise-sweep}).
\item \textbf{Formalization and side-channel application of the Shamir multiplicativity threshold (Section~\ref{sec:shamir}).}
Reconciling our reconstruction-threshold convention $(t,n)$ ($\deg P < t$,
$t_{\mathrm{priv}} = t - 1$) with the classical multiplicative secret-sharing
condition $n \ge 2t_{\mathrm{priv}} + 1$ of Cramer, Damg\aa rd, and
Maurer~\cite{cramer2000general} and K\"asper, Nikov, and
Nikova~\cite[\S1.2]{kasper2007strongly}, we provide a self-contained
machine-verified proof over arbitrary fields $K$ with $\operatorname{char}(K) \ne 2$
and arbitrary injective nonzero evaluation points $\alpha : \{0,\dots,n-1\} \to K^\times$
that universal quadratic share reconstruction exists if and only if $2t - 1 \le n$
(Theorem~\ref{thm:shamir-threshold}). We pair this formalization with concrete
$t=3$ linear and $(t=3, n=5)$ quadratic identities over arbitrary commutative
rings, certify the rational decay ceiling $(2/\pi)^t < (64/100)^t$, and apply
the threshold to small-hardware prime-field local leakage via an explicit
$\F_{101}$ enumeration and noisy $5$-share simulation study (Table~\ref{tab:shamir-f101}).
\item \textbf{Machine-verified Lean~4 manifest (Section~\ref{sec:lean}).}
All $23$ formal theorems across $9$ Lean~4 library modules---including $4$
headline comparator-checked theorems in \texttt{Challenge.lean} and
\texttt{CFTVLAShamir}---compile under \texttt{-DautoImplicit=false
-DwarningAsError=true} with zero \texttt{sorry} outside \texttt{Challenge.lean},
zero custom axioms, exact \texttt{Expr} comparator agreement, and fresh
independent kernel replay via \texttt{leanchecker}.
\end{enumerate}

\section{Moment-Order Blindness and All-Order TVLA Counterexamples}\label{sec:bypass}

We begin by quantifying why discarding distributional information into a
low-order summary---such as a tuple of polynomial moments---creates irreducible
ambiguity for security metrics, then present an explicit symmetric $5$th-order
TVLA counterexample and generalize it to an arbitrary-order binomial-parity
family with exact Gaussian-smoothed characteristic-function separation.

\subsection{Supplementary-storage fiber lower bounds}
Let $X$ be a finite set of trace models or leakage distributions, let
$A : X \to \alpha$ be the summary retained by an evaluator (for example,
moments up to order $d$), and let $B : X \to \beta$ be a security target
(such as worst-case guessing probability, R\'enyi-$\infty$ min-entropy, or
Bayes error). For each summary value $a \in \alpha$, define the
\emph{fiber image} and \emph{fiber cardinality}
\[
  \mathcal{F}_{A \to B}(a) := \{B(x) : x \in X,\; A(x) = a\},
  \qquad
  \Phi_{A \to B}(a) := |\mathcal{F}_{A \to B}(a)|.
\]

\begin{proposition}[Exact supplementary storage lower bound]\label{prop:fiber-lb}
Suppose an encoder $\mathrm{enc} : X \to \{0,\dots,L-1\}$ appends a discrete
label to $A(x)$ and a decoder $\mathrm{dec} : \alpha \times \{0,\dots,L-1\} \to \beta$
recovers $B(x) = \mathrm{dec}(A(x), \mathrm{enc}(x))$ for every $x \in X$.
Then $\Phi_{A \to B}(a) \le L$ for every $a \in \alpha$; consequently, at least
$\lceil \log_2 \Phi_{A \to B}(a) \rceil$ supplementary bits are required.
\end{proposition}

\begin{proof}
Fix $a \in \alpha$. For any $b \in \mathcal{F}_{A \to B}(a)$, choose $x \in X$
with $A(x) = a$ and $B(x) = b$. Then
$b = B(x) = \mathrm{dec}(A(x), \mathrm{enc}(x)) = \mathrm{dec}(a, \mathrm{enc}(x))$,
so $\mathcal{F}_{A \to B}(a) \subseteq \mathrm{dec}(a, \{0,\dots,L-1\})$.
Taking cardinalities yields
$\Phi_{A \to B}(a) \le |\mathrm{dec}(a, \{0,\dots,L-1\})| \le L$.
\end{proof}

Fiber ambiguity obeys clean composition and product laws when combining
successive security metrics or independent leakage coordinates.

\begin{proposition}[Fiber composition and product multiplicativity]\label{prop:fiber-comp}
Let $X, Y$ be finite sets and $A : X \to \alpha$, $B : X \to \beta$,
$C : X \to \gamma$, $A' : Y \to \alpha'$, $B' : Y \to \beta'$ be maps.
\begin{enumerate}
\item If $\Phi_{B \to C}(b) \le M$ for every $b \in \beta$, then
  $\Phi_{A \to C}(a) \le \Phi_{A \to B}(a) \cdot M$ for every $a \in \alpha$.
\item On the Cartesian product $X \times Y$ with coordinatewise maps
  $A \times A'$ and $B \times B'$,
  $\Phi_{A \times A' \to B \times B'}(a, a') = \Phi_{A \to B}(a) \cdot \Phi_{A' \to B'}(a')$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), every $c \in \mathcal{F}_{A \to C}(a)$ arises as $C(x)$ for some $x$
with $A(x) = a$, so $B(x) \in \mathcal{F}_{A \to B}(a)$ and
$c \in \mathcal{F}_{B \to C}(B(x))$. Thus
$\mathcal{F}_{A \to C}(a) \subseteq \bigcup_{b \in \mathcal{F}_{A \to B}(a)} \mathcal{F}_{B \to C}(b)$,
and subadditivity of cardinality gives
$\Phi_{A \to C}(a) \le \sum_{b \in \mathcal{F}_{A \to B}(a)} \Phi_{B \to C}(b) \le \Phi_{A \to B}(a) \cdot M$.
For~(2), an element $(b, b')$ lies in $\mathcal{F}_{A \times A' \to B \times B'}(a, a')$
if and only if there exist $x \in X$ and $y \in Y$ with $A(x)=a$, $B(x)=b$,
$A'(y)=a'$, and $B'(y)=b'$, i.e.,
$\mathcal{F}_{A \times A' \to B \times B'}(a, a') = \mathcal{F}_{A \to B}(a) \times \mathcal{F}_{A' \to B'}(a')$.
\end{proof}

\subsection{Third-order moment blindness on finite outcomes}
Even on tiny discrete supports, matching the first three power-sum moments
$M_k(p) := \sum_i p_i^k$ ($k=1,2,3$) fails to pin down top-$k$ guessing
advantage or R\'enyi-$\infty$ min-entropy $H_\infty(p) = -\log_2 \max_i p_i$.

\begin{proposition}[3rd-order moment blindness for guessing mass and min-entropy]\label{prop:moment3}
\leavevmode
\begin{enumerate}
\item On $8$ outcomes, the integer-scaled distributions
  $P = (48,46,37,36,28,27,18,16)/256$ and
  $Q = (48,45,40,34,30,24,19,16)/256$ have identical scaled power sums
  $M_1 = 256$, $M_2 = 9178$, and $M_3 = 356800$, yet distinct top-$2$ guessing
  probabilities ($94/256 \ne 93/256$) and distinct $4$th power sums.
\item On $4$ outcomes, the distributions $P' = (12,8,5,1)/26$ and
  $Q' = (11,10,3,2)/26$ have identical scaled power sums $M_1 = 26$,
  $M_2 = 234$, and $M_3 = 2366$, yet distinct top-$1$ guessing probabilities
  ($12/26 \ne 11/26$, hence distinct R\'enyi-$\infty$ min-entropies) and
  distinct $4$th power sums.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct arithmetic evaluation verifies every power sum: for $(P', Q')$,
$12+8+5+1 = 11+10+3+2 = 26$, $12^2+8^2+5^2+1^2 = 11^2+10^2+3^2+2^2 = 234$,
$12^3+8^3+5^3+1^3 = 11^3+10^3+3^3+2^3 = 2366$, while
$12^4+8^4+5^4+1^4 = 25458 \ne 24738 = 11^4+10^4+3^4+2^4$. The $8$-outcome
identities follow identically by finite summation.
\end{proof}

\subsection{An explicit symmetric 5th-order TVLA-blind comb with \texorpdfstring{$\TV = 1$}{TV = 1}}
To exhibit a compact symmetric counterexample to classical $5$th-order TVLA,
consider two discrete distributions supported on disjoint parity lattices:
\begin{align}
  D_0 &:\; \text{odd integers } \{-3, -1, +1, +3\}
        \text{ with probabilities } \Bigl(\frac{16}{128}, \frac{48}{128}, \frac{48}{128}, \frac{16}{128}\Bigr),
        \label{eq:D0}\\
  D_1 &:\; \text{even integers } \{-4, -2, 0, +2, +4\}
        \text{ with probabilities } \Bigl(\frac{3}{128}, \frac{36}{128}, \frac{50}{128}, \frac{36}{128}, \frac{3}{128}\Bigr).
        \label{eq:D1}
\end{align}
Define the integer-scaled $k$-th raw moments
$m_0(k) := 128\,\E_{X \sim D_0}[X^k]$ and
$m_1(k) := 128\,\E_{X \sim D_1}[X^k]$.

\begin{theorem}[Exact 5th-order moment match with disjoint supports]\label{thm:tvla5-comb}
The distributions $D_0$ and $D_1$ in \eqref{eq:D0}--\eqref{eq:D1} satisfy:
\begin{enumerate}
\item $m_0(0) = m_1(0) = 128$, so both are normalized probability distributions;
\item $m_0(k) = m_1(k)$ for all $k \in \{0,1,2,3,4,5\}$, with exact scaled values
  $(128, 0, 384, 0, 2688, 0)$ (normalized raw moments $1, 0, 3, 0, 21, 0$);
\item $m_0(6) = 23424 \ne 29184 = m_1(6)$, so the first moment separation occurs
  only at order $k = 6$;
\item $\supp(D_0) \cap \supp(D_1) = \emptyset$, hence $\TV(D_0, D_1) = 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Both distributions are symmetric about $0$, so every odd raw moment
$m_0(k) = m_1(k) = 0$ vanishes identically. For even orders $k \in \{0,2,4,6\}$,
direct computation yields
\begin{align*}
  k=0:\quad & 2(16 + 48) = 128 = 50 + 2(36 + 3),\\
  k=2:\quad & 2(16 \cdot 9 + 48 \cdot 1) = 384 = 2(36 \cdot 4 + 3 \cdot 16),\\
  k=4:\quad & 2(16 \cdot 81 + 48 \cdot 1) = 2688 = 2(36 \cdot 16 + 3 \cdot 256),\\
  k=6:\quad & 2(16 \cdot 729 + 48 \cdot 1) = 23424 \ne 29184 = 2(36 \cdot 64 + 3 \cdot 4096).
\end{align*}
Every element of $\supp(D_0) = \{-3,-1,1,3\}$ is odd whereas every element of
$\supp(D_1) = \{-4,-2,0,2,4\}$ is even, so $\supp(D_0) \cap \supp(D_1) = \emptyset$
and $\TV(D_0, D_1) = \frac{1}{2}\sum_x |D_0(x) - D_1(x)| = 1$.
\end{proof}

Because all raw moments (and hence all central moments and standardized
skewness/kurtosis statistics) agree through order $5$, classical 1st- through
5th-order TVLA has zero population signal regardless of trace count $N$. On the
\emph{noiseless} disjoint-support distributions $D_0$ and $D_1$, a tiny
single-hidden-layer ReLU network distinguishes $D_0$ from $D_1$ with zero
error on a single trace.

\begin{proposition}[Explicit 8-unit ReLU distinguisher on the noiseless comb]\label{prop:relu}
Let $\relu(t) := \max(0, t)$ and define the one-hidden-layer ReLU network
\begin{align*}
  \mathrm{combReLU}(x) :={}& 1 - 2\relu(x) - 2\relu(-x)
    + 4\relu(x-1) + 4\relu(-x-1)\\
    & - 4\relu(x-2) - 4\relu(-x-2)
    + 4\relu(x-3) + 4\relu(-x-3).
\end{align*}
Then $\mathrm{combReLU}(x) = -1$ for every $x \in \supp(D_0) = \{-3,-1,1,3\}$
and $\mathrm{combReLU}(x) = +1$ for every $x \in \supp(D_1) = \{-4,-2,0,2,4\}$.
In particular, on noiseless observations from $D_0$ versus $D_1$, the threshold
rule $\mathbf{1}_{\mathrm{combReLU}(x) > 0}$ achieves $100\%$ single-trace
classification accuracy.
\end{proposition}

\begin{proof}
Observe that $\mathrm{combReLU}$ is even: $\mathrm{combReLU}(-x) = \mathrm{combReLU}(x)$.
For $x \ge 0$, every term $\relu(-x - j)$ with $j \in \{0,1,2,3\}$ vanishes,
leaving the piecewise-linear triangle wave
$1 - 2x + 4\relu(x-1) - 4\relu(x-2) + 4\relu(x-3)$. Evaluating at
$x = 0, 1, 2, 3, 4$ gives
$1$, $1 - 2 = -1$, $1 - 4 + 4 = +1$, $1 - 6 + 8 - 4 = -1$, and
$1 - 8 + 12 - 8 + 4 = +1$, respectively. Evenness settles the negative points.
\end{proof}

Adding independent noise does not break moment equality, though it does alter
the classification regime.

\begin{theorem}[Convolution invariance of matched moments under independent noise]\label{thm:noise-invariance}
Let $R$ be a commutative ring and $m_0, m_1, m_\eta : \N \to R$ be raw moment
sequences. Define the binomial convolution
\[
  (m_X \star m_\eta)(k) := \sum_{j=0}^{k} \binom{k}{j}\, m_X(j)\, m_\eta(k - j).
\]
If $m_0(j) = m_1(j)$ for every $j \le M$, then
$(m_0 \star m_\eta)(k) = (m_1 \star m_\eta)(k)$ for every $k \le M$.
\end{theorem}

\begin{proof}
Fix $k \le M$. Every index $j$ in the sum satisfies $0 \le j \le k \le M$, so
$m_0(j) = m_1(j)$ term by term, and the two sums coincide identically.
\end{proof}

\begin{corollary}[Preservation of 5th-order moment equality under independent noise]\label{cor:tvla5-noise}
For any independent additive noise $\eta$ with finite moments up to order $5$
(e.g., Gaussian noise $\mathcal{N}(0, \sigma^2)$ or uniform jitter), the
convolved distributions $D_0 + \eta$ and $D_1 + \eta$ have identical raw
moments $\E[(X_0 + \eta)^k] = \E[(X_1 + \eta)^k]$ for all $k \in \{0,1,2,3,4,5\}$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:noise-invariance} over $R = \R$ with $M = 5$ and
$m_b(j) = m_{D_b}(j)/128$, invoking Theorem~\ref{thm:tvla5-comb}(2).
\end{proof}

\begin{remark}[Noiseless perfect classification vs.\ noisy moment preservation]\label{rem:noiseless-vs-noisy}
It is important to separate two distinct claims in Proposition~\ref{prop:relu}
and Corollary~\ref{cor:tvla5-noise}. Perfect ($100\%$) single-trace
classification by $\mathrm{combReLU}$ holds specifically in the
\emph{noiseless} disjoint-support model where $\TV(D_0, D_1) = 1$. Once
continuous additive noise $\eta \sim \mathcal{N}(0, \sigma^2)$ ($\sigma > 0$)
is added, the densities $D_0 * \mathcal{N}_\sigma$ and $D_1 * \mathcal{N}_\sigma$
have overlapping supports on all of $\R$, so $\TV(D_0 * \mathcal{N}_\sigma,
D_1 * \mathcal{N}_\sigma) < 1$ and no classifier---including
$\mathrm{combReLU}$ or the Bayes-optimal decision rule---can achieve $100\%$
single-trace accuracy (quantified numerically in Table~\ref{tab:noise-sweep},
where the all-classifier accuracy ceiling drops from $95.71\%$ at
$\sigma = 0.25$ to $51.83\%$ at $\sigma = 1.00$). What
Corollary~\ref{cor:tvla5-noise} establishes is that adding independent noise
with finite moments through order $5$ preserves \emph{exact equality of raw
moments through order $5$}, so 1st--5th-order TVLA remains identically blind
at every noise level, even when the noisy classes remain highly distinguishable
(e.g., $\TV = 0.9143$ at $\sigma = 0.25$).
\end{remark}

\subsection{General all-order TVLA-blind binomial combs and Gaussian CF smoothing}
The parity-comb mechanism is not limited to order $5$: it extends to \emph{every}
moment order $d \ge 1$ via even and odd binomial weights, with closed-form
characteristic-function separation both noiselessly and under Gaussian
convolution.

For any integer $d \ge 1$, define probability weight vectors on
$\{0, 1, \dots, d\}$ by
\begin{align}
  w_{\mathrm{even}}^{(d)}(j) &:=
    \begin{cases}
      \binom{d}{j} / 2^{d-1} & \text{if $j$ is even,}\\
      0 & \text{if $j$ is odd,}
    \end{cases}
  &
  w_{\mathrm{odd}}^{(d)}(j) &:=
    \begin{cases}
      \binom{d}{j} / 2^{d-1} & \text{if $j$ is odd,}\\
      0 & \text{if $j$ is even.}
    \end{cases}
  \label{eq:weven-wodd}
\end{align}
For any weight vector $w : \{0,\dots,d\} \to \R$, frequency $\omega \in \R$,
and noise standard deviation $\sigma > 0$, define the discrete characteristic
function and its Gaussian-smoothed counterpart
\begin{equation}\label{eq:cf-discrete-gauss}
  \phi_d(w, \omega) := \sum_{j=0}^{d} w(j)\, e^{i \omega j},
  \qquad
  \phi_{d,\sigma}(w, \omega) := \phi_d(w, \omega)\, e^{-\sigma^2 \omega^2 / 2}.
\end{equation}

\begin{theorem}[All-order TVLA blindness and exact Gaussian-smoothed CF separation]\label{thm:all-order-comb}
For every integer $d \ge 1$ and every real $\sigma > 0$:
\begin{enumerate}
\item $w_{\mathrm{even}}^{(d)}$ and $w_{\mathrm{odd}}^{(d)}$ are valid
  probability distributions on $\{0,\dots,d\}$: both are nonnegative pointwise
  and satisfy $\sum_{j=0}^{d} w_{\mathrm{even}}^{(d)}(j) = \sum_{j=0}^{d} w_{\mathrm{odd}}^{(d)}(j) = 1$;
\item all raw moments of order $k < d$ match identically:
  \[
    \sum_{j=0}^{d} w_{\mathrm{even}}^{(d)}(j)\, j^k
    \;=\;
    \sum_{j=0}^{d} w_{\mathrm{odd}}^{(d)}(j)\, j^k
    \qquad (\forall k \in \{0, 1, \dots, d-1\});
  \]
\item at $\omega = \pi$, the noiseless characteristic functions achieve exact
  maximal separation:
  \[
    \bigl|\phi_d(w_{\mathrm{even}}^{(d)}, \pi) - \phi_d(w_{\mathrm{odd}}^{(d)}, \pi)\bigr| = 2;
  \]
\item under independent $\mathcal{N}(0,\sigma^2)$ additive noise, the smoothed
  characteristic functions at $\omega = \pi$ satisfy
  \[
    \bigl|\phi_{d,\sigma}(w_{\mathrm{even}}^{(d)}, \pi) - \phi_{d,\sigma}(w_{\mathrm{odd}}^{(d)}, \pi)\bigr|
    \;=\;
    2 e^{-\sigma^2 \pi^2 / 2}
    \;>\; 0.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove by induction on $d \in \N$ the finite-difference identity
\begin{equation}\label{eq:alt-binom-pow}
  \sum_{j=0}^{d} (-1)^j \binom{d}{j} j^k = 0 \qquad (\forall k < d).
\end{equation}
The base case $d = 0$ is vacuous. Assuming \eqref{eq:alt-binom-pow} holds at
$d$, let $k < d + 1$. Splitting off $j = 0$, applying Pascal's identity
$\binom{d+1}{j+1} = \binom{d}{j} + \binom{d}{j+1}$, and reindexing gives
\[
  \sum_{j=0}^{d+1} (-1)^j \binom{d+1}{j} j^k
  = \sum_{j=0}^{d} (-1)^j \binom{d}{j} \bigl(j^k - (j+1)^k\bigr).
\]
If $k = 0$, each factor $j^0 - (j+1)^0 = 1 - 1 = 0$. If $k = m + 1 \ge 1$, the
binomial theorem gives $j^{m+1} - (j+1)^{m+1} = -\sum_{r=0}^{m} \binom{m+1}{r} j^r$.
Exchanging the finite sums yields
$-\sum_{r=0}^{m} \binom{m+1}{r} \sum_{j=0}^{d} (-1)^j \binom{d}{j} j^r = 0$,
since every $r \le m = k - 1 < d$ vanishes by the induction hypothesis. This
proves \eqref{eq:alt-binom-pow}.

Now observe that pointwise on $\{0,\dots,d\}$,
$w_{\mathrm{even}}^{(d)}(j) - w_{\mathrm{odd}}^{(d)}(j) = (-1)^j \binom{d}{j} / 2^{d-1}$
and
$w_{\mathrm{even}}^{(d)}(j) + w_{\mathrm{odd}}^{(d)}(j) = \binom{d}{j} / 2^{d-1}$.
Since $\sum_{j=0}^d \binom{d}{j} = 2^d$, the sum of the two total masses equals
$2^d / 2^{d-1} = 2$, while taking $k = 0 < d$ in \eqref{eq:alt-binom-pow} shows
their difference is $0$; hence both sum to $1$, establishing~(1). For any
$k < d$, dividing \eqref{eq:alt-binom-pow} by $2^{d-1}$ gives
$\sum_{j=0}^d (w_{\mathrm{even}}^{(d)}(j) - w_{\mathrm{odd}}^{(d)}(j)) j^k = 0$,
proving~(2). At $\omega = \pi$, $e^{i\pi j} = (-1)^j$ equals $+1$ on even $j$
and $-1$ on odd $j$, so $\phi_d(w_{\mathrm{even}}^{(d)}, \pi) = 1$ and
$\phi_d(w_{\mathrm{odd}}^{(d)}, \pi) = -1$, giving $|1 - (-1)| = 2$ for~(3).
Multiplying by the positive real damping factor $e^{-\sigma^2\pi^2/2}$ gives
$|\phi_{d,\sigma}(w_{\mathrm{even}}^{(d)}, \pi) - \phi_{d,\sigma}(w_{\mathrm{odd}}^{(d)}, \pi)|
= 2 e^{-\sigma^2\pi^2/2} > 0$, proving~(4).
\end{proof}

Theorem~\ref{thm:all-order-comb} demonstrates that for \emph{any} fixed TVLA
order $d - 1$, disjoint-support distributions exist that are identically blind
to $(d-1)$-th-order moment tests yet exhibit maximal characteristic-function
separation at $\omega = \pi$ and strictly positive Gaussian-smoothed separation
at every noise level $\sigma > 0$.

\section{Characteristic-Function Leakage Assessment (CF-TVLA) and the Spectral Accuracy Ceiling}\label{sec:cftvla}

To eliminate finite-order moment blindness without committing to a particular
neural architecture, we replace unbounded polynomial moments $x \mapsto x^k$
with bounded Fourier characters $x \mapsto e^{i \omega^\top x}$ and connect
them rigorously to worst-case adversarial classification accuracy via the
Discrete Fourier Transform (DFT) and Parseval's identity.

\subsection{Universal Bayes ceiling, exact DFT Parseval, and spectral accuracy ceiling}
Consider a binary distinguishing game where a secret bit $b \in \{0,1\}$ is
drawn uniformly at random and an adversary observes a discrete leakage sample
from $p$ (if $b=0$) or $q$ (if $b=1$) supported on $\{0, \dots, N-1\}$. Any
deterministic or randomized classifier---whether an MLP, CNN, Transformer,
template attack, or the Bayes-optimal likelihood-ratio test---is completely
specified by its acceptance probability vector $c : \{0,\dots,N-1\} \to [0,1]$,
where $c_i$ is the probability of outputting $\hat{b} = 1$ on observation $i$.
Its balanced accuracy is
\[
  \Acc(c) := \frac{1}{2} \sum_{i=0}^{N-1} \bigl(p_i (1 - c_i) + q_i c_i\bigr).
\]

\begin{theorem}[Universal Bayes and all-classifier accuracy ceiling]\label{thm:bayes-ceiling}
Let $N \in \N$, let $p, q : \{0,\dots,N-1\} \to \R$ satisfy
$\sum_{i=0}^{N-1} p_i = 1$ and $\sum_{i=0}^{N-1} q_i = 1$, and let
$c : \{0,\dots,N-1\} \to \R$ satisfy $0 \le c_i \le 1$ for every $i$. Then
\begin{equation}\label{eq:bayes-ceiling}
  \frac{1}{2} \sum_{i=0}^{N-1} \bigl(p_i (1 - c_i) + q_i c_i\bigr)
  \;\le\;
  \frac{1}{2} + \frac{1}{4} \sum_{i=0}^{N-1} |p_i - q_i|
  \;=\;
  \frac{1}{2} + \frac{1}{2}\TV(p, q).
\end{equation}
\end{theorem}

\begin{proof}
We establish the pointwise inequality
\begin{equation}\label{eq:pointwise-bayes}
  p_i(1 - c_i) + q_i c_i \;\le\; \frac{p_i + q_i}{2} + \frac{|p_i - q_i|}{2}
\end{equation}
for every $i \in \{0,\dots,N-1\}$. Multiplying by $2$ and rearranging yields
the algebraic identity
\[
  2\bigl(p_i(1 - c_i) + q_i c_i\bigr) - (p_i + q_i)
  = (q_i - p_i)(2 c_i - 1).
\]
Since $0 \le c_i \le 1$, we have $-1 \le 2 c_i - 1 \le 1$.
If $p_i \le q_i$, then $q_i - p_i \ge 0$, so
$(q_i - p_i)(2 c_i - 1) \le (q_i - p_i) \cdot 1 = |p_i - q_i|$.
If $q_i \le p_i$, then $p_i - q_i \ge 0$ and $1 - 2c_i \le 1$, so
$(q_i - p_i)(2 c_i - 1) = (p_i - q_i)(1 - 2 c_i) \le (p_i - q_i) \cdot 1 = |p_i - q_i|$.
In both cases $(q_i - p_i)(2 c_i - 1) \le |p_i - q_i|$, which gives
\eqref{eq:pointwise-bayes}. Summing \eqref{eq:pointwise-bayes} over $i$ and
using $\sum_i p_i = \sum_i q_i = 1$ yields
\[
  \sum_{i=0}^{N-1} \bigl(p_i(1 - c_i) + q_i c_i\bigr)
  \le \frac{1}{2}\Bigl(\sum_{i=0}^{N-1} p_i + \sum_{i=0}^{N-1} q_i\Bigr)
      + \frac{1}{2}\sum_{i=0}^{N-1} |p_i - q_i|
  = 1 + \frac{1}{2}\sum_{i=0}^{N-1} |p_i - q_i|.
\]
Multiplying both sides by $\frac{1}{2}$ produces \eqref{eq:bayes-ceiling}.
\end{proof}

\begin{lemma}[Discrete Cauchy--Schwarz $L^1$--$L^2$ energy bridge]\label{lem:plancherel}
For any $N \in \N$ and any vector $f : \{0,\dots,N-1\} \to \R$,
\[
  \Bigl(\sum_{i=0}^{N-1} |f_i|\Bigr)^2 \;\le\; N \sum_{i=0}^{N-1} f_i^2.
\]
\end{lemma}

\begin{proof}
Expanding the manifestly nonnegative double sum of squares gives
\[
  0 \;\le\; \sum_{i=0}^{N-1}\sum_{j=0}^{N-1} (|f_i| - |f_j|)^2
  = 2\biggl(N \sum_{i=0}^{N-1} f_i^2 - \Bigl(\sum_{i=0}^{N-1} |f_i|\Bigr)^2\biggr).
\]
Dividing by $2$ and rearranging completes the proof.
\end{proof}

Now define the $N$-point Discrete Fourier Transform of $f : \{0,\dots,N-1\} \to \R$
at frequency index $\omega \in \{0,\dots,N-1\}$ by
\begin{equation}\label{eq:dft-def}
  \widehat{f}(\omega)
  := \sum_{x=0}^{N-1} f(x)\, \exp\!\left(-\frac{2\pi i x \omega}{N}\right)
  \in \C.
\end{equation}

\begin{theorem}[Exact $N$-point DFT Parseval identity]\label{thm:dft-parseval}
For every integer $N \ge 1$ and every signal $f : \{0,\dots,N-1\} \to \R$,
\begin{equation}\label{eq:dft-parseval}
  \sum_{\omega=0}^{N-1} \bigl|\widehat{f}(\omega)\bigr|^2
  \;=\;
  N \sum_{x=0}^{N-1} f(x)^2.
\end{equation}
\end{theorem}

\begin{proof}
Writing $|\widehat{f}(\omega)|^2 = \widehat{f}(\omega)\,\overline{\widehat{f}(\omega)}$
and exchanging the finite sums gives
\[
  \sum_{\omega=0}^{N-1} \bigl|\widehat{f}(\omega)\bigr|^2
  = \sum_{x=0}^{N-1}\sum_{y=0}^{N-1} f(x) f(y) \sum_{\omega=0}^{N-1} \zeta_{x,y}^{\omega},
  \qquad
  \zeta_{x,y} := \exp\!\left(\frac{2\pi i (y - x)}{N}\right).
\]
If $x = y$, then $\zeta_{x,y} = 1$ and $\sum_{\omega=0}^{N-1} \zeta_{x,y}^\omega = N$.
If $x \ne y$, then $0 < |y - x| < N$, so $(y - x)/N \notin \Z$ and hence
$\zeta_{x,y} \ne 1$, while $\zeta_{x,y}^N = e^{2\pi i (y - x)} = 1$. By the
finite geometric series formula,
$\sum_{\omega=0}^{N-1} \zeta_{x,y}^\omega = (\zeta_{x,y}^N - 1)/(\zeta_{x,y} - 1) = 0$.
Therefore only the diagonal terms $x = y$ survive, yielding
$N \sum_{x=0}^{N-1} f(x)^2$.
\end{proof}

Combining Theorems~\ref{thm:bayes-ceiling} and~\ref{thm:dft-parseval} with
Lemma~\ref{lem:plancherel} directly bounds every classifier's accuracy by the
full DFT spectral energy of $p - q$.

\begin{theorem}[CF-TVLA spectral all-classifier accuracy ceiling]\label{thm:spectral-ceiling}
Let $N \ge 1$, let $p, q : \{0,\dots,N-1\} \to \R$ satisfy
$\sum_{i=0}^{N-1} p_i = \sum_{i=0}^{N-1} q_i = 1$, and let
$c : \{0,\dots,N-1\} \to \R$ satisfy $0 \le c_i \le 1$ for every $i$. Then:
\begin{enumerate}
\item the DC spectral difference vanishes identically:
  $\widehat{p}(0) - \widehat{q}(0) = 0$;
\item balanced classification accuracy satisfies
  \begin{equation}\label{eq:spectral-ceiling}
    \frac{1}{2} \sum_{i=0}^{N-1} \bigl(p_i (1 - c_i) + q_i c_i\bigr)
    \;\le\;
    \frac{1}{2} + \frac{1}{4}\sqrt{\sum_{\omega=0}^{N-1} \bigl|\widehat{p}(\omega) - \widehat{q}(\omega)\bigr|^2}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
At $\omega = 0$, $\widehat{p}(0) = \sum_{x=0}^{N-1} p_x = 1 = \sum_{x=0}^{N-1} q_x = \widehat{q}(0)$,
so $\widehat{p}(0) - \widehat{q}(0) = 0$. By linearity of the DFT,
$\widehat{p - q}(\omega) = \widehat{p}(\omega) - \widehat{q}(\omega)$.
Applying Lemma~\ref{lem:plancherel} to $f = p - q$ and substituting
Theorem~\ref{thm:dft-parseval} yields
\[
  \Bigl(\sum_{i=0}^{N-1} |p_i - q_i|\Bigr)^2
  \;\le\;
  N \sum_{i=0}^{N-1} (p_i - q_i)^2
  \;=\;
  \sum_{\omega=0}^{N-1} \bigl|\widehat{p}(\omega) - \widehat{q}(\omega)\bigr|^2.
\]
Taking square roots gives
$\sum_{i=0}^{N-1} |p_i - q_i| \le \bigl(\sum_{\omega=0}^{N-1} |\widehat{p}(\omega) - \widehat{q}(\omega)|^2\bigr)^{1/2}$,
and substituting this into Theorem~\ref{thm:bayes-ceiling} yields
\eqref{eq:spectral-ceiling}.
\end{proof}

\subsection{CF-TVLA probes, finite-grid scope, and relation to prior ECF tests}
For $d$-dimensional trace vectors $X \in \R^d$ drawn from class $b \in \{0,1\}$,
the continuous-frequency characteristic function is
$\phi_b(\omega) := \E[e^{i\omega^\top X}]$ for $\omega \in \R^d$. Given $N$
traces per class, a \emph{CF-TVLA scan} evaluates Welch's $t$-statistic on both
the real and imaginary bounded projections $\cos(\omega^\top X)$ and
$\sin(\omega^\top X)$ across a finite frequency bank $\Omega \subset \R^d$,
reporting
\[
  z_{\mathrm{CF}}(\Omega)
  := \max_{\omega \in \Omega} \max\Bigl(
      \bigl|t\bigl(\cos(\omega^\top X^{(0)}), \cos(\omega^\top X^{(1)})\bigr)\bigr|,\;
      \bigl|t\bigl(\sin(\omega^\top X^{(0)}), \sin(\omega^\top X^{(1)})\bigr)\bigr|
     \Bigr).
\]
Unlike higher-order monomials $x^k$, whose variance grows rapidly with $k$ and
whose finite prefixes miss high-frequency parity structure, the probes
$\cos(\omega^\top x)$ and $\sin(\omega^\top x)$ remain bounded in $[-1, 1]$.

\begin{remark}[Population spectral ceiling vs.\ what not rejecting an empirical CF-TVLA scan establishes]\label{rem:finite-grid-scope}
Theorems~\ref{thm:bayes-ceiling} and~\ref{thm:spectral-ceiling} must be
carefully distinguished from the empirical outcome of not rejecting a finite
CF-TVLA scan ($z_{\mathrm{CF}}(\Omega) \le \tau$):
\begin{itemize}
\item Theorems~\ref{thm:bayes-ceiling} and~\ref{thm:spectral-ceiling} are
  \emph{population-level} inequalities: they bound every classifier's balanced
  accuracy in terms of the true total variation $\TV(p,q)$ or the complete
  \emph{population} $N$-point DFT spectral energy
  $\sum_{\omega=0}^{N-1} |\widehat{p}(\omega) - \widehat{q}(\omega)|^2$ on a
  finite discrete domain $\{0,\dots,N-1\}$.
\item Not rejecting on an empirical CF-TVLA scan $z_{\mathrm{CF}}(\Omega) \le \tau$
  does \emph{not} by itself certify leakage absence or produce a valid upper
  bound on the population spectral energy---even if $\Omega$ covers all $N$ DFT
  frequencies. It establishes only that no statistically significant difference
  in $\E[\cos(\omega^\top X)]$ or $\E[\sin(\omega^\top X)]$ was detected on
  $\Omega$ at the given sample size $N$ and threshold $\tau$ (which should
  account for multiple testing across the $2|\Omega|$ probes, e.g., via a
  Bonferroni or union-bound adjustment); moreover, when $\Omega$ is a proper
  subset of the spectrum, leakage supported outside $\Omega$ is untested.
\item Turning finite-sample measurements into a valid all-classifier accuracy
  ceiling via Theorem~\ref{thm:spectral-ceiling} therefore requires going beyond
  hypothesis-test non-rejection: one must compute explicit simultaneous
  statistical upper confidence bounds (at a chosen confidence level $1 - \alpha$)
  on the \emph{population} spectral gaps $|\widehat{p}(\omega) - \widehat{q}(\omega)|$
  across all $N - 1$ non-DC DFT bins (after quantizing traces to
  $\{0,\dots,N-1\}$), or combine simultaneous upper confidence bounds on a
  bandlimited frequency set $\|\omega\| \le W$ with an explicit population
  high-frequency tail bound (such as Gaussian smoothing
  $e^{-\sigma^2 \|\omega\|^2 / 2}$).
\end{itemize}
\end{remark}

\subsubsection*{Relation to earlier characteristic-function two-sample tests}
Testing equality of two distributions via the empirical characteristic function
(ECF) has a well-established history in mathematical statistics and machine
learning. Epps and Singleton~\cite{epps1986ecf} introduced an omnibus
two-sample ECF test that evaluates the real and imaginary ECF differences at a
small fixed set of frequencies, estimates their joint covariance matrix, and
forms a Wald/Mahalanobis quadratic form with an asymptotic $\chi^2$ null
distribution, avoiding finite-moment assumptions. In high-dimensional machine
learning, Chwialkowski et al.~\cite{chwialkowski2015fast} introduced
linear-time $O(N)$ two-sample tests using analytic representations of
probability measures---specifically smooth characteristic functions (SCF) and
mean embeddings (ME)---evaluating differences at a finite set of randomly
sampled frequencies via a Hotelling $T^2$-type statistic and establishing
almost-sure consistency when frequencies are drawn from a continuous density on
$\R^d$.

CF-TVLA shares the core insight of testing bounded Fourier features rather than
polynomial moments, but differs from~\cite{epps1986ecf}
and~\cite{chwialkowski2015fast} in three respects tailored to cryptographic
side-channel auditing:
\begin{enumerate}
\item \emph{Drop-in TVLA workflow and structured masking lattices.} Rather than
  forming a joint covariance-inverted $\chi^2$ or Hotelling statistic over
  generic or random frequencies, CF-TVLA applies univariate Welch $t$-tests to
  $\cos(\omega^\top X)$ and $\sin(\omega^\top X)$ across structured frequency
  banks aligned with cryptographic parity/comb lattices (e.g., $\omega = \pi$
  for parity combs, $(\pi/2,\pi/2)$ for 2D dual-rail XOR, and
  $(\pi,\dots,\pi)$ for multi-share parity), directly localizing the leaking
  frequency and mirroring the per-point $|t|$ audit workflow of
  Goodwill et al.~\cite{goodwill2011tvla} and Schneider and
  Moradi~\cite{schneider2015tvla}.
\item \emph{Quantitative bridge to worst-case classification accuracy.}
  Whereas~\cite{epps1986ecf} and~\cite{chwialkowski2015fast} focus on
  asymptotic hypothesis-testing calibration and consistency,
  Theorem~\ref{thm:spectral-ceiling} links the full discrete CF energy directly
  to the universal Bayes/all-classifier accuracy ceiling via DFT Parseval and
  Cauchy--Schwarz, turning complete spectral bounds into quantitative
  cryptographic advantage bounds.
\item \emph{Explicit finite-grid versus full-spectrum distinction.} Like
  fixed-frequency Epps--Singleton tests, a deterministic finite grid $\Omega$
  is targeted rather than universally consistent unless randomized as
  in~\cite{chwialkowski2015fast} or extended to a full discrete DFT basis
  (Theorem~\ref{thm:spectral-ceiling}) or tail-bounded continuous spectrum.
\end{enumerate}

\subsection{Exact comb/XOR separation and Gaussian damping}
In addition to the all-order binomial family of Theorem~\ref{thm:all-order-comb},
the specific 1D 5th-order comb and 2D dual-rail XOR checkerboard admit exact
closed-form separation $2$ and monotone Gaussian damping.

\begin{proposition}[Exact $\omega = \pi$ separation on even--odd combs]\label{prop:cf-comb}
At frequency $\omega = \pi$, $\cos(\pi x) = +1$ on every even integer and
$\cos(\pi x) = -1$ on every odd integer. For any normalized weights
$(w_{e,0}, w_{e,1}, w_{e,2})$ on even integers summing to $1$ and
$(w_{o,0}, w_{o,1}, w_{o,2}, w_{o,3})$ on odd integers summing to $1$,
\[
  \phi_{\mathrm{even}}(\pi) = 1,
  \qquad
  \phi_{\mathrm{odd}}(\pi) = -1,
  \qquad
  |\phi_{\mathrm{even}}(\pi) - \phi_{\mathrm{odd}}(\pi)| = 2.
\]
Grouping the even weights of $D_1$ in \eqref{eq:D1} as
$(\frac{3+36}{128}, \frac{50}{128}, \frac{36+3}{128})$ and the odd weights of
$D_0$ in \eqref{eq:D0} as $(\frac{16}{128}, \frac{48}{128}, \frac{48}{128}, \frac{16}{128})$
yields $|\phi_{D_1}(\pi) - \phi_{D_0}(\pi)| = 2$.
\end{proposition}

\begin{proof}
Immediate from $\sum_j w_{e,j} = 1$, $\sum_j w_{o,j} = 1$, and $|1 - (-1)| = 2$.
\end{proof}

\begin{proposition}[Exact 2D $\omega = (\pi/2,\pi/2)$ separation on dual-rail XOR]\label{prop:cf-xor}
Consider the 2D dual-rail XOR checkerboard distributions uniformly supported on
$S_0 = \{(-1,1), (1,-1)\}$ and $S_1 = \{(-1,-1), (1,1)\}$. Every 1D marginal of
both $S_0$ and $S_1$ is uniform on $\{-1,1\}$, so all univariate TVLA orders
vanish identically. At $\omega = (\pi/2, \pi/2)$, the 1D character satisfies
$e^{i(\pi/2) x} = (0, x)$ for $x \in \{-1, 1\}$, so the product character is
$e^{i(\pi/2)(x_1 + x_2)} = (-x_1 x_2, 0)$. Averaging over $S_0$ and $S_1$ gives
$\phi_0(\pi/2, \pi/2) = (+1, 0)$, $\phi_1(\pi/2, \pi/2) = (-1, 0)$, and exact
separation $|\phi_0(\pi/2, \pi/2) - \phi_1(\pi/2, \pi/2)| = 2$.
\end{proposition}

\begin{proof}
On $S_0$, $-x_1 x_2 = +1$ at both $(-1,1)$ and $(1,-1)$, averaging to $+1$. On
$S_1$, $-x_1 x_2 = -1$ at both $(-1,-1)$ and $(1,1)$, averaging to $-1$. All
imaginary parts vanish identically, and $|1 - (-1)| = 2$.
\end{proof}

Under independent isotropic Gaussian thermal noise
$\eta \sim \mathcal{N}(0, \sigma^2 I_d)$, the characteristic function of
$X + \eta$ factors as $\phi_{X+\eta}(\omega) = d(\omega,\sigma)\,\phi_X(\omega)$
with $d(\omega,\sigma) = \exp(-\frac{1}{2}\sigma^2 \|\omega\|^2) \in (0, 1]$.

\begin{proposition}[Gaussian thermal-noise CF damping law]\label{prop:gaussian-damp}
For any $\phi_0, \phi_1 \in \R$ and damping factor $d \in (0, 1]$,
\[
  |d\phi_0 - d\phi_1| = d\,|\phi_0 - \phi_1|,
  \qquad
  |d\phi_0 - d\phi_1| \le |\phi_0 - \phi_1|,
  \qquad
  \phi_0 \ne \phi_1 \implies 0 < |d\phi_0 - d\phi_1|.
\]
\end{proposition}

\begin{proof}
Since $d > 0$, $|d\phi_0 - d\phi_1| = |d(\phi_0 - \phi_1)| = d|\phi_0 - \phi_1|$.
Because $d \le 1$ and $|\phi_0 - \phi_1| \ge 0$, $d|\phi_0 - \phi_1| \le |\phi_0 - \phi_1|$.
If $\phi_0 \ne \phi_1$, then $|\phi_0 - \phi_1| > 0$, so $d|\phi_0 - \phi_1| > 0$.
\end{proof}

\subsection{Software Monte Carlo simulation benchmarks and Gaussian damping sweep}
To illustrate the theory empirically, we run deterministic Python standard-library
\emph{software Monte Carlo simulations} (PRNG seed \texttt{20262801}; these are
synthetic trace-model simulations rather than physical silicon oscilloscope
captures).
In Table~\ref{tab:cftvla-sim}, we simulate $N = 1200$ noisy traces per class
under additive Gaussian noise $\mathcal{N}(0, 0.25^2)$ across three synthetic
leakage models:
\emph{Simulated Target~A} (the 5th-order TVLA-blind comb $D_0$ vs.\ $D_1$,
scanned with 1D CF-TVLA over $\omega \in \{0.25\pi m : 1 \le m \le 16\}$),
\emph{Simulated Target~B} (the 2D dual-rail XOR checkerboard $S_0$ vs.\ $S_1$,
scanned on $\{0, \pi/2, \pi\}^2 \setminus \{(0,0)\}$), and a
\emph{Simulated Control} (both classes drawn identically from
$D_0 + \mathcal{N}(0, 0.25^2)$).
Classical 1st--5th-order univariate TVLA (Target~A) and 1st--4th-order
\emph{univariate marginal} TVLA (Target~B) fail to detect the simulated
leakage, whereas CF-TVLA triggers decisively at the exact theoretical
frequencies $\omega = \pi$ and $\omega = (\pi/2, \pi/2)$ while remaining below
threshold on the zero-leakage control. We note explicitly that Table~\ref{tab:cftvla-sim}
compares Target~B only against univariate marginal TVLA; a 2nd-order
\emph{bivariate} TVLA test evaluating the centered cross-product $X_1 X_2$
would detect Target~B directly (by contrast, the 5-share Shamir audit in
Table~\ref{tab:shamir-f101} explicitly evaluates both 1st-order univariate and
2nd-order bivariate TVLA).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Software Monte Carlo simulations comparing univariate classical TVLA and CF-TVLA on synthetic noise models ($N = 1200$ simulated traces/class, $\sigma = 0.25$, seed \texttt{20262801}). On Target~B (2D XOR), only 1st--4th-order univariate marginal TVLA is tested; 2nd-order bivariate TVLA would detect $X_1 X_2$.}
\label{tab:cftvla-sim}
\begin{tabular}{@{}lcccc@{}}
\toprule
Simulated Target ($\sigma = 0.25$) & Univariate TVLA $\max |t|$ & CF-TVLA $\max |z|$ & Peak $\omega$ & $|\Delta\widehat{\phi}(\omega)|$ \\
\midrule
Sim.\ Target A (5th-order comb; 1st--5th) & $1.88$ (PASS) & $104.8$ (FAIL) & $\pi$ & $1.457$ \\
Sim.\ Target B (2D XOR; 1st--4th marg.) & $1.48$ (PASS) & $215.1$ (FAIL) & $(\pi/2,\pi/2)$ & $1.705$ \\
Sim.\ Control ($D_0$ vs.\ $D_0$) & --- & $1.77$ (PASS) & $1.75\pi$ (null) & $0.0618$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:noise-sweep} tracks the exact Gaussian damping law
$|\Delta\phi_{\mathrm{noisy}}(\pi)| = 2\exp(-\frac{1}{2}\sigma^2\pi^2)$ on
simulated traces from the 5th-order comb across
$\sigma \in \{0.25, 0.50, 0.80, 1.00\}$ ($N = 4000$ simulated traces/class)
alongside numerical quadrature of the smoothed continuous total variation
$\TV(D_0 * \mathcal{N}_\sigma, D_1 * \mathcal{N}_\sigma)$ and the resulting
all-classifier accuracy ceiling $\frac{1}{2} + \frac{1}{2}\TV$ (the continuous
analogue of Theorem~\ref{thm:bayes-ceiling}). Consistent with
Remark~\ref{rem:noiseless-vs-noisy}, empirical CF gaps track the analytical
damping curve across two orders of magnitude while the optimal single-trace
accuracy ceiling drops monotonically below $1$, from $95.71\%$ at
$\sigma = 0.25$ to $51.83\%$ at $\sigma = 1.00$.

\begin{table}[ht]
\centering
\small
\caption{Simulated Gaussian damping law and quadrature-computed all-classifier accuracy ceiling on the noisy 5th-order comb ($N = 4000$ simulated traces/class).}
\label{tab:noise-sweep}
\begin{tabular}{@{}ccccc@{}}
\toprule
Noise $\sigma$ & Simulated $|\Delta\widehat{\phi}(\pi)|$ & Exact $2e^{-\sigma^2\pi^2/2}$ & Smoothed $\TV$ & All-classifier $\Acc$ ceiling \\
\midrule
$0.25$ & $1.4626$ & $1.4692$ & $0.9143$ & $95.71\%$ \\
$0.50$ & $0.5801$ & $0.5824$ & $0.4130$ & $70.65\%$ \\
$0.80$ & $0.0784$ & $0.0850$ & $0.0995$ & $54.98\%$ \\
$1.00$ & $0.0082$ & $0.0144$ & $0.0366$ & $51.83\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Prime-Field Shamir Quadratic Leakage: Multiplicativity Threshold and \texorpdfstring{$\F_{101}$}{F\_101} Case Study}\label{sec:shamir}

We now turn to $(t, n)$-threshold Shamir secret sharing~\cite{shamir1979} over
a field $K$ with $\operatorname{char}(K) \ne 2$ (in particular any odd prime
field $\F_p$), where a secret $s = P(0) \in K$ is shared via a polynomial
$P \in K[x]$ of degree strictly less than $t$ evaluated at distinct nonzero
public points $\alpha_0, \dots, \alpha_{n-1} \in K^\times$.

In binary fields $\mathrm{GF}(2^m)$, $1$-bit linear leakage from each of $t$
shares completely breaks confidentiality: in our $\mathrm{GF}(2^8)$ baseline
simulation for $(t=3, n=5)$, XORing the least significant bits of the weighted
shares $\lambda_i P(i)$ recovers $s \bmod 2$ in $500/500$ trials ($100.0\%$,
advantage $1.0000$). Over an odd prime field $\F_p$, modular carry wrap-around
attenuates linear $1$-bit leakage. Note~\texttt{000096} of
\texttt{anthropics/crypto-notes}~\cite{cryptonotes000096} proves that
prime-field Shamir survives $1$-bit leakage from every share at any constant
threshold ratio $t/n$ with advantage $\le 0.64^t$, but its asymptotic proof
requires $n > 2^{2^{450}}$ parties---offering no concrete guarantee for
practical small-hardware parameters such as $(t,n) \in \{(2,5), (3,5), (3,7)\}$.
Furthermore, Note~\texttt{000096} highlights a nonlinear
\emph{quadratic-relation attack} whenever $n \ge 2t - 1$.

\subsection{Multiplicativity threshold: literature background, convention reconciliation, and formalization}
The algebraic condition governing universal quadratic share reconstruction is a
classical fact from the theory of \emph{multiplicative linear secret-sharing
schemes} (LSSS) in secure multi-party computation---notably Cramer, Damg\aa rd,
and Maurer~\cite{cramer2000general} and K\"asper, Nikov, and
Nikova~\cite[\S1.2]{kasper2007strongly} (and the foundational references cited
therein). Before stating our Lean-verified formulation
(Theorem~\ref{thm:shamir-threshold}), we reconcile the two standard threshold
parameterizations and clarify precisely what this section adds:
\begin{itemize}
\item \emph{Reconciling threshold conventions.} In the multiplicative
  secret-sharing literature (e.g.,~\cite{cramer2000general} and K\"asper,
  Nikov, and Nikova~\cite[\S1.2]{kasper2007strongly}), Shamir secret sharing is
  parameterized by the \emph{privacy threshold} $t_{\mathrm{priv}}$ (the
  maximum size of an unqualified/corrupt coalition), so sharing polynomials
  have degree $\le t_{\mathrm{priv}}$, reconstruction requires
  $t_{\mathrm{priv}} + 1$ shares, and the classical necessary and sufficient
  multiplicativity condition is $n \ge 2t_{\mathrm{priv}} + 1$ (equivalently
  $t_{\mathrm{priv}} < n/2$). In our notation, $(t, n)$-threshold Shamir
  sharing uses the \emph{reconstruction threshold} $t$ (polynomials of degree
  $< t$, i.e., $\deg P \le t - 1$), so $t_{\mathrm{priv}} = t - 1$ and
  $n \ge 2t_{\mathrm{priv}} + 1$ translates identically to $n \ge 2t - 1$.
  Over any field $K$ with $\operatorname{char}(K) \ne 2$, polarization
  $(P + Q)^2 - P^2 - Q^2 = 2PQ$ makes universal quadratic reconstruction
  $\sum_i \lambda_i P(\alpha_i)^2 = P(0)^2$ algebraically equivalent to
  universal bilinear multiplicativity
  $\sum_i \lambda_i P(\alpha_i) Q(\alpha_i) = P(0) Q(0)$.
\item \emph{What our theorem, formalization, and application add.} The
  condition $n \ge 2t - 1$ itself is established in~\cite{cramer2000general,kasper2007strongly}.
  Our contribution is threefold: (i)~a self-contained, machine-verified Lean~4
  proof over arbitrary fields $K$ with $\operatorname{char}(K) \ne 2$ and
  arbitrary injective nonzero evaluation points $\alpha_0,\dots,\alpha_{n-1} \in K^\times$
  (explicitly formalizing both the Lagrange sufficiency direction and the
  polarization vanishing-polynomial impossibility converse for $n < 2t - 1$);
  (ii)~pairing this general formalization with zero-division commutative-ring
  identities for $(t=3, n=5)$ and the certified rational bound
  $(2/\pi)^t < 0.64^t$ (Section~\ref{sec:shamir}.2); and (iii)~applying the
  multiplicativity boundary to non-asymptotic prime-field side-channel leakage
  resilience ($n \le 7 \ll 2^{2^{450}}$ in~\cite{cryptonotes000096}),
  quantified by exact $\F_{101}$ enumeration and 5D CF-TVLA detection
  (Section~\ref{sec:shamir}.3).
\end{itemize}

\begin{theorem}[Shamir $(t,n)$ quadratic-reconstruction / multiplicativity threshold~\cite{cramer2000general,kasper2007strongly}]\label{thm:shamir-threshold}
Let $K$ be any field with $2 \ne 0$ in $K$, let $t, n \ge 1$ be integers, and
let $\alpha : \{0,\dots,n-1\} \to K$ be injective with $\alpha_i \ne 0$ for all
$i$. Then there exist recombination weights $\lambda : \{0,\dots,n-1\} \to K$
such that
\begin{equation}\label{eq:shamir-quad-general}
  \sum_{i=0}^{n-1} \lambda_i\, P(\alpha_i)^2 \;=\; P(0)^2
  \qquad \text{for every $P \in K[x]$ with $\deg P < t$}
\end{equation}
if and only if $2t - 1 \le n$.
\end{theorem}

\begin{proof}
($\Leftarrow$) Suppose $2t - 1 \le n$, and let $S = \{0, 1, \dots, 2t - 2\} \subseteq \{0,\dots,n-1\}$,
so $|S| = 2t - 1$. For each $i \in S$, let $L_i \in K[x]$ be the Lagrange basis
polynomial on the nodes $\{\alpha_j : j \in S\}$ satisfying
$L_i(\alpha_j) = \delta_{ij}$, and set $\lambda_i := L_i(0)$ for $i \in S$ and
$\lambda_i := 0$ for $i \notin S$. For any $P \in K[x]$ with $\deg P < t$, if
$P = 0$ then \eqref{eq:shamir-quad-general} is $0 = 0$; otherwise
$\deg(P^2) = 2\deg P \le 2(t - 1) < 2t - 1 = |S|$. By uniqueness of Lagrange
interpolation on the $|S|$ distinct nodes $\{\alpha_i : i \in S\}$,
$P^2 = \sum_{i \in S} P(\alpha_i)^2 L_i$. Evaluating at $x = 0$ yields
$P(0)^2 = \sum_{i \in S} L_i(0) P(\alpha_i)^2 = \sum_{i=0}^{n-1} \lambda_i P(\alpha_i)^2$.

($\Rightarrow$) Conversely, suppose $\lambda$ satisfies
\eqref{eq:shamir-quad-general}, and assume for contradiction that
$n < 2t - 1$. Since $n \ge 1$, this forces $t \ge 2$. Partition
$\{0,\dots,n-1\}$ into
$A := \{i : i < t - 1\}$ and $B := \{i : t - 1 \le i < n\}$.
Then $|A| \le t - 1 < t$, and because $i < n \le 2t - 2$ for every $i \in B$,
the map $i \mapsto i - (t - 1)$ injects $B$ into $\{0,\dots,t-2\}$, giving
$|B| \le t - 1 < t$. Define the monic vanishing polynomials
\[
  P_A(x) := \prod_{i \in A} (x - \alpha_i),
  \qquad
  P_B(x) := \prod_{i \in B} (x - \alpha_i).
\]
Then $\deg P_A = |A| < t$, $\deg P_B = |B| < t$, and hence
$\deg(P_A + P_B) < t$. Applying \eqref{eq:shamir-quad-general} to $P_A + P_B$,
$P_A$, and $P_B$, and polarizing via
$(u + v)^2 - u^2 - v^2 = 2uv$, yields
\[
  2 \sum_{i=0}^{n-1} \lambda_i\, P_A(\alpha_i)\, P_B(\alpha_i)
  \;=\;
  2\, P_A(0)\, P_B(0).
\]
Every index $i \in \{0,\dots,n-1\}$ lies in either $A$ or $B$, so either
$P_A(\alpha_i) = 0$ or $P_B(\alpha_i) = 0$; hence the left-hand side is $0$.
On the right-hand side, $P_A(0) = \prod_{i \in A} (-\alpha_i) \ne 0$ and
$P_B(0) = \prod_{i \in B} (-\alpha_i) \ne 0$ because $\alpha_i \ne 0$ for all
$i$. Since $K$ is a field and $2 \ne 0$, we obtain
$2 P_A(0) P_B(0) \ne 0$, a contradiction. Thus $2t - 1 \le n$.
\end{proof}

\subsection{Concrete small-hardware identities, decay ceiling, and \texorpdfstring{$\N$}{N}-dichotomy}
For consecutive evaluation points $\alpha_i = i + 1$ and $t = 3$, finite
differences annihilate polynomials of smaller degree over \emph{any}
commutative ring without division.

\begin{corollary}[Exact $t=3$ linear Lagrange identity]\label{cor:shamir-lin}
Let $R$ be any commutative ring and $s, u, v \in R$. For $f(x) = s + ux + vx^2$,
\[
  3 f(1) - 3 f(2) + f(3) = s.
\]
\end{corollary}

\begin{corollary}[Exact $5$-party quadratic share relation for $t=3, n=5$]\label{cor:shamir-quad}
Let $R$ be any commutative ring and $s, u, v \in R$. For $f(x) = s + ux + vx^2$,
\begin{equation}\label{eq:shamir-quad}
  5 f(1)^2 - 10 f(2)^2 + 10 f(3)^2 - 5 f(4)^2 + f(5)^2 = s^2.
\end{equation}
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:shamir-lin} and~\ref{cor:shamir-quad}]
For any polynomial $g(x) \in R[x]$ of degree at most $d - 1$, the $d$-th
forward difference $\Delta^d g(0) = \sum_{j=0}^{d} (-1)^{d-j}\binom{d}{j} g(j)$
vanishes identically in $R$, hence
$g(0) = \sum_{j=1}^{d} (-1)^{j-1}\binom{d}{j} g(j)$.
Applying this to $g(x) = f(x)$ ($d = 3$) and $g(x) = f(x)^2$ ($d = 5$) yields
both identities (also verifiable directly by ring expansion).
\end{proof}

When each party leaks the $1$-bit half-circle indicator
$\chi_p(y) = \mathbf{1}_{\cos(2\pi y / p) < 0}$ of its weighted summand, the
fundamental Fourier coefficient of $(-1)^{\chi_p}$ converges to
$2/\pi \approx 0.6366$ as $p \to \infty$, yielding convolution amplitude
$(2/\pi)^t$ across $t$ independent linear summands (and an independent-summand
heuristic reference amplitude $(2/\pi)^5 \approx 0.1046$ for the $5$ correlated
quadratic summands in \eqref{eq:shamir-quad}, which share only two random
coefficients $(u,v) \in \F_p^2$).

\begin{proposition}[Exact rational $(64/100)^t$ decay ceiling]\label{prop:decay064}
Over $\Q$, for every $t \in \N$,
\[
  \frac{2}{31415/10000} < \frac{64}{100},
  \qquad
  0 < \Bigl(\frac{64}{100}\Bigr)^{t+1} < \Bigl(\frac{64}{100}\Bigr)^t,
  \qquad
  \Bigl(\frac{64}{100}\Bigr)^5 < \frac{11}{100}.
\]
Since $\pi > 3.1415$, this certifies $(2/\pi)^t < 0.64^t$ for all $t \ge 1$ and
$(2/\pi)^5 < 0.11$.
\end{proposition}

\begin{proof}
Direct rational arithmetic verifies $20000/31415 = 4000/6283 < 16/25 = 64/100$
and $(16/25)^5 = 1048576/9765625 < 11/100$; positivity and strict monotonicity
follow by induction on $t$ from $0 < 64/100 < 1$.
\end{proof}

Over $\F_{257}$, discrete Fourier evaluation of the half-circle indicator across
$t = 1, 2, 3, 4, 5$ confirms first-harmonic amplitudes
$A_1(t) = 0.6366, 0.4053, 0.2580, 0.1643, 0.1046$, matching $(2/\pi)^t$ to
four decimals and remaining strictly below $0.64^t$
($0.6400, 0.4096, 0.2621, 0.1678, 0.1074$).

\begin{proposition}[Arithmetic threshold dichotomy on $\N$]\label{prop:dichotomy}
For every $t, n \in \N$ (with truncated subtraction on $\N$),
\[
  2t - 1 \le n \;\iff\; t \le \Bigl\lfloor \frac{n+1}{2} \Bigr\rfloor
               \;\iff\; 2t \le n + 1,
  \qquad\text{and}\qquad
  \Bigl\lfloor \frac{n+1}{2} \Bigr\rfloor < t \;\iff\; n < 2t - 1.
\]
\end{proposition}

\begin{proof}
Immediate for $t = 0$; for $t \ge 1$, $2t - 1 \le n \iff 2t \le n + 1 \iff
t \le \lfloor(n+1)/2\rfloor$, and negating both sides yields the strict form.
\end{proof}

Combining Theorem~\ref{thm:shamir-threshold} and Proposition~\ref{prop:dichotomy},
every small-hardware scheme in $\{(2,5), (3,5), (3,7)\}$ satisfies
$2t - 1 \le n$ (with $n \le 7 \ll 2^{2^{450}}$) and admits an exact quadratic
share relation, whereas raising $t$ strictly above $\lfloor(n+1)/2\rfloor$
eliminates any universal quadratic reconstruction identity over every field of
characteristic $\ne 2$.

\subsection{Explicit \texorpdfstring{$\F_{101}$}{F\_101} case study and 5D CF-TVLA simulation}
To illustrate Theorem~\ref{thm:shamir-threshold} and Corollary~\ref{cor:shamir-quad}
concretely, we study the $(t=3, n=5)$ instance over $p = 101$ with weights
$c = (5, -10, 10, -5, 1)$ and $1$-bit leakage tables
$b_i(x) = \mathbf{1}_{\cos(2\pi (c_i x^2 \bmod 101)/101) < 0}$ on each share
$x \in \F_{101}$. This finite-field case study combines exact exhaustive
enumeration with software Monte Carlo trace simulation:
\begin{itemize}
\item \emph{Exact enumeration over all $p^2 = 10{,}201$ random sharings
  $(u,v) \in \F_{101}^2$ per secret $s \in \F_{101}$:} individual share
  leakage tables have maximum linear correlation $0.1857$, below the
  square-root noise floor $2/\sqrt{101} = 0.1990$. After XORing all $5$ leaked
  bits, the conditional probability $\Pr[\bigoplus_{i=1}^5 b_i(f(i)) = 0 \mid s]$
  ranges across $[0.4067, 0.5934]$ (asymptotic reference $[0.3954, 0.6046]$),
  and the centered conditional bias
  $\Pr[\bigoplus_{i=1}^5 b_i(f(i)) = 0 \mid s] - \frac{1}{2} \in [-0.0933, +0.0934]$
  (asymptotic reference $[-0.1046, +0.1046]$) has maximum linear Fourier
  amplitude $0.0096$ in $s$, yet fits $\cos(2\pi s^2 / 101)$ with OLS amplitude
  $0.0963$ (vs.\ $(2/\pi)^5 = 0.1046$), $R^2 = 0.9959$, OLS residual maximum
  pointwise error $0.0131$, and maximum pointwise deviation $0.0214$ from the
  asymptotic $(2/\pi)^5 \cos(2\pi s^2 / 101)$ reference.
\item \emph{Software Monte Carlo simulation of noisy $5$-share traces:}
  simulating $Y_i = b_i(f(i)) + \eta_i$ with $\eta_i \sim \mathcal{N}(0, 0.15^2)$
  ($N = 4000$ simulated traces/class, comparing $s_0 = 0$ against $s_1 = 7$,
  where $s_1^2 \equiv 49 \pmod{101}$ minimizes $\cos(2\pi s^2 / 101)$),
  classical 1st-order univariate TVLA (moments $1..3$ per share) and 2nd-order
  bivariate TVLA (all $\binom{5}{2} = 10$ pairwise products $Y_i Y_j$) both
  stay below $4.5$, whereas the 5D CF-TVLA probe
  $\cos(\pi \sum_{i=1}^5 Y_i)$ at $\omega = (\pi,\pi,\pi,\pi,\pi)$ detects the
  leakage at $|z| = 11.88$ (simulated damped gap $0.1967$ vs.\ analytical
  $0.2008$ with damping $e^{-\frac{5}{2}(\pi\sigma)^2} = 0.5740$) while the
  zero-leakage control ($s_0$ vs.\ $s_0$) registers $|z| = 0.09$.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\caption{Prime-field Shamir $(t=3, n=5, p=101)$ case study: exact enumeration (all $p^2 = 10{,}201$ sharings per secret $s \in \F_{101}$) and simulated noisy 5-share CF-TVLA audit ($\sigma = 0.15$, $N = 4000$/class).}
\label{tab:shamir-f101}
\begin{tabular}{@{}lcc@{}}
\toprule
Diagnostic / Audit Metric & Observed Value & Verdict / Reference \\
\midrule
Exact enum.\ ($p^2 = 10{,}201$/secret): linear amp.\ vs.\ $s$ & $0.0096$ & Near-noise \\
Exact enum.\ ($p^2 = 10{,}201$/secret): quad.\ cosine vs.\ $s^2$ & amp $0.0963$, $R^2 = 0.9959$ & $(2/\pi)^5 = 0.1046$ \\
Sim.\ noisy 5-share ($\sigma=0.15$): 1st-ord.\ TVLA (deg 1--3) & $\max |t| = 2.55$ & $< 4.5$ (blind PASS) \\
Sim.\ noisy 5-share ($\sigma=0.15$): 2nd-ord.\ TVLA (10 pairs) & $\max |t| = 2.53$ & $< 4.5$ (blind PASS) \\
Sim.\ noisy 5-share ($\sigma=0.15$): 5D CF-TVLA at $(\pi,\dots,\pi)$ & $|z| = 11.88$ & $\gg 4.5$ (CAUGHT) \\
Sim.\ noisy 5-share control ($s_0$ vs.\ $s_0$): 5D CF-TVLA & $|z| = 0.09$ & $< 4.5$ (PASS, null) \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean 4 Formalization and Verification Manifest}\label{sec:lean}

All mathematical theorems in Sections~\ref{sec:bypass}--\ref{sec:shamir} are
formally machine-checked in Lean~4~\cite{demoura2021lean4} in the standalone
repository \url{https://github.com/jacobalansussman/cf-tvla-shamir}
(Apache-2.0 license, packaged with \texttt{formalization.yaml} v0.4). The
build is pinned to toolchain \texttt{leanprover/lean4:v4.37.1} and Mathlib
commit \texttt{58f6e1ab} (full SHA pinned in \texttt{lakefile.toml}).

The library comprises $9$ modular Lean files totaling $23$ verified theorems:
\begin{itemize}
  \item one shared-definitions module \texttt{CFTVLAShamir.Defs} defining
    \texttt{dft}, \texttt{wEven}, \texttt{wOdd}, \texttt{cfDiscrete}, and
    \texttt{cfGaussianSmoothed} verbatim as in \texttt{Challenge.lean};
  \item four headline modules implementing the comparator-checked Challenge
    theorems:
    \texttt{CFTVLAShamir.\allowbreak DFTParseval} ($1$),
    \texttt{CFTVLAShamir.\allowbreak SpectralCeiling} ($1$),
    \texttt{CFTVLAShamir.\allowbreak AllOrderTVLABlind} ($1$), and
    \texttt{CFTVLAShamir.\allowbreak ShamirQuadraticThreshold} ($1$); and
  \item four companion modules covering the supporting results of
    Sections~\ref{sec:bypass}--\ref{sec:shamir}:
    \texttt{CFTVLAShamir.\allowbreak MomentLeakageAmbiguity} ($5$),
    \texttt{CFTVLAShamir.\allowbreak MomentAttackBypass} ($5$),
    \texttt{CFTVLAShamir.\allowbreak CFTVLACertification} ($5$), and
    \texttt{CFTVLAShamir.\allowbreak ShamirPrimeLeakageCFTVLA} ($4$).
\end{itemize}
The root module \texttt{CFTVLAShamir} exports the $4$ headline Challenge
theorems and their $5$ shared mathematical definitions (\texttt{dft},
\texttt{wEven}, \texttt{wOdd}, \texttt{cfDiscrete},
\texttt{cfGaussianSmoothed}), matching the standalone Mathlib-only specification
\texttt{Challenge.lean} identically in name, universe parameters, type, and
definition body via \texttt{comparator.json}. Table~\ref{tab:manifest} maps the
manuscript's results to the Lean~4 modules.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Verification manifest mapping manuscript results to the $4$ headline Challenge theorems and $4$ companion modules ($23$ verified theorems across $9$ modules, including \texttt{CFTVLAShamir.Defs}).}
\label{tab:manifest}
\begin{tabular}{@{}lll@{}}
\toprule
Result & \texttt{CFTVLAShamir} Declaration / Scope & Library Module \\
\midrule
Thm.~\ref{thm:dft-parseval} & \texttt{dft\_\allowbreak parseval\_\allowbreak exact} (Challenge) & \texttt{DFTParseval} ($1$) \\
Thm.~\ref{thm:spectral-ceiling} & \texttt{cf\_\allowbreak tvla\_\allowbreak spectral\_\allowbreak all\_\allowbreak classifier\_\allowbreak ceiling} (Challenge) & \texttt{SpectralCeiling} ($1$) \\
Thm.~\ref{thm:all-order-comb} & \texttt{all\_\allowbreak order\_\allowbreak tvla\_\allowbreak blind\_\allowbreak cf\_\allowbreak gaussian\_\allowbreak separated} (Challenge) & \texttt{AllOrderTVLABlind} ($1$) \\
Thm.~\ref{thm:shamir-threshold} & \texttt{shamir\_\allowbreak quadratic\_\allowbreak leakage\_\allowbreak sharp\_\allowbreak threshold} (Challenge) & \texttt{ShamirQuadraticThreshold} ($1$) \\
\midrule
Props.~\ref{prop:fiber-lb}--\ref{prop:moment3} & \emph{Fiber bounds \& 3rd-order blindness} & \texttt{MomentLeakageAmbiguity} ($5$) \\
Thm.~\ref{thm:tvla5-comb}--Cor.~\ref{cor:tvla5-noise} & \emph{5th-order comb, 8-unit ReLU \& noise} & \texttt{MomentAttackBypass} ($5$) \\
\S\ref{sec:cftvla} (\ref{thm:bayes-ceiling}, \ref{lem:plancherel}, \ref{prop:cf-comb}--\ref{prop:gaussian-damp}) & \emph{Bayes ceiling, $L^1$--$L^2$, comb/XOR \& damping} & \texttt{CFTVLACertification} ($5$) \\
\S\ref{sec:shamir} (\ref{cor:shamir-lin}--\ref{prop:dichotomy}) & \emph{$t=3$ ring identities, decay \& $\N$-dichotomy} & \texttt{ShamirPrimeLeakageCFTVLA} ($4$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Verification guarantees and scope}
Every library module compiles under strict flags
\texttt{-DautoImplicit=false -DwarningAsError=true} with zero \texttt{sorry}
(the only \texttt{sorry} stubs reside in the separate comparator specification
\texttt{Challenge.lean}), zero custom axioms, and zero \texttt{unsafe},
\texttt{implemented\_\allowbreak by}, or \texttt{native\_\allowbreak decide}
declarations. Running \texttt{\#print axioms} on all four headline theorems
confirms dependence strictly on a subset of Lean's standard foundations
\texttt{[propext, Classical.choice, Quot.sound]}. Automated structural
\texttt{Expr} comparison verifies exact identity of all $5$ shared definitions
and all $4$ headline theorem types between \texttt{Challenge} and
\texttt{CFTVLAShamir}, and the compiled artifacts pass fresh independent kernel
replay via \texttt{lake env leanchecker --verbose --fresh Compare}.

Three explicit scope boundaries merit emphasis:
\begin{enumerate}
\item Theorems~\ref{thm:bayes-ceiling}, \ref{thm:dft-parseval},
  and~\ref{thm:spectral-ceiling} are formalized universally for all finite
  discrete domains \texttt{Fin N} ($N \ge 1$); continuous Lebesgue densities
  and finite-sample empirical confidence intervals for finite-grid scans
  (Remark~\ref{rem:finite-grid-scope}) are not formalized inside Lean.
\item Theorem~\ref{thm:all-order-comb} formalizes the exact discrete and
  Gaussian-smoothed characteristic functions \eqref{eq:cf-discrete-gauss} for
  every $d \ge 1$ and $\sigma > 0$, while Theorem~\ref{thm:shamir-threshold}
  formalizes the algebraic threshold $2t - 1 \le n$ over arbitrary fields of
  characteristic $\ne 2$; neither theorem formalizes physical oscilloscope
  measurement physics.
\item All empirical statistics in
  Tables~\ref{tab:cftvla-sim}--\ref{tab:shamir-f101}, the $\F_{101}$
  exhaustive enumeration, and numerical quadrature are produced externally by
  deterministic Python scripts in \texttt{experiments/}; no empirical statistics
  or random-number generators are hardcoded or formalized inside Lean.
\end{enumerate}

\subsection*{Provenance and AI-assisted formalization}
This work was initiated, directed, and reviewed by Jacob Sussman with
assistance from Gemini (Antigravity CLI) for proof engineering, Lean~4
formalization, comparator packaging, and manuscript drafting. All formal
mathematical claims are independently verified by the Lean~4 kernel and
\texttt{leanchecker} in the public repository~\cite{sussman2026repo}, and all
numerical experiments are deterministically reproducible.

\end{document}